\documentclass[12pt]{amsart}
\pdfoutput=1
\usepackage[utf8]{inputenc}
\usepackage{graphicx,cite}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
]{hyperref}
\usepackage{amsmath,amssymb}
\usepackage{amsthm}
\usepackage{color}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{fillbetween}
\allowdisplaybreaks

\makeatletter
\def\l@section{\@tocline{1}{12pt plus2pt}{0pt}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2pc}{2pc}{}}
\makeatother

\makeatletter
\def\subsection{\@startsection{subsection}{2}{\z@}%
  {-3.25ex\@plus -1ex \@minus -.2ex}%
  {1.5ex \@plus .2ex}%
  {\normalfont\bfseries\boldmath}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{.5\linespacing\@plus.7\linespacing}{-.5em}%
  {\normalfont\bfseries\boldmath}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {3.25ex \@plus1ex \@minus.2ex}%
  {-1em}%
  {\normalfont\normalsize\bfseries}}
\makeatother

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\theoremstyle{plain}

\numberwithin{equation}{section}
\newtheorem{ques}[thm]{Question}

\theoremstyle{plain}
\newcommand{\thistheoremname}{}
\newtheorem{genericthm}[thm]{\thistheoremname}

\newtheorem*{genericthm*}{\thistheoremname}
\newenvironment{namedthm*}[1]
  {\renewcommand{\thistheoremname}{#1}\begin{genericthm*}}
  {\end{genericthm*}}

\newcommand{\D}{{\mathbb D}}

\newcommand{\C}{{\mathbb C}}

\newcommand{\re}{{\rm Re}\,}

\newcommand{\calS}{{\mathcal S}}

\makeatletter
\newcommand{\vast}{\bBigg@{4}}
\newcommand{\Vast}{\bBigg@{5}}
\makeatother

\def\udot#1{\ifmmode\oalign{$#1$\crcr\hidewidth.\hidewidth}
  \else\oalign{#1\crcr\hidewidth.\hidewidth}\fi}
\def\T{\mathbb{T}}
\def\beq{\begin{equation}}
\def\eeq{\end{equation}}
\makeatletter
\newcommand{\doublewidetilde}[1]{{\mathpalette\double@widetilde{#1}}}
\newcommand{\double@widetilde}[2]{%
  \sbox\z@{$\m@th#1\widetilde{#2}$}%
  \ht\z@=.9\ht\z@\widetilde{\box\z@}}
\makeatother

\makeatletter
\def\@makefnmark{\leavevmode
  \raise.9ex\hbox{\fontsize\sf@size\z@\normalfont\tiny\@thefnmark}}
\makeatother

\usetikzlibrary{arrows.meta,calc}
\definecolor{edgeblue}{RGB}{32,86,153}
\definecolor{edgered}{RGB}{176,54,45}

\begin{document}

\hypersetup{
  pdftitle={Sharp Constants for a Variant of Korenblum's Problem in the Bergman Space A²(D)},
  pdfauthor={Bingyang Hu},
  pdfkeywords={Bergman space, Korenblum's problem, sharp constants, Schur functions}
}

\title[Sharp Korenblum constants in the Bergman space]
{Sharp constants for a variant of
Korenblum's problem in the Bergman space $A^2(\D)$}
\author{Bingyang Hu}
\address[Bingyang Hu]{Department of Mathematics and Statistics,
Auburn University, Auburn, Alabama 36849, U.S.A.}
\email{bzh0108@auburn.edu}
\date{December 14, 2026}

\begin{abstract}
We consider a variant of Korenblum's problem in the Bergman space
$A^2(\D)$. For each positive integer $m$, let $\calS_m$ be the
class of holomorphic functions $\varphi$ on the unit disc satisfying
$\|\varphi\|_\infty\leq1$ and $\varphi(z)=\varphi(0)+O(z^m)$ as
$z\to0$. Let $\kappa_m$ be the supremum of the radii $r\in(0,1)$
for which
\[
  |\varphi(z)|\leq|z|\quad\text{for }r<|z|<1
  \quad\Longrightarrow\quad
  \|\varphi h\|_{A^2}\leq\|zh\|_{A^2}
\]
for every $\varphi\in\calS_m$ and every $h\in A^2(\D)$.

For every $m\geq10$, we prove that the sharp Korenblum constant
$\kappa_m$ for this class is the unique solution in $(0,1)$ of
\[
             \frac{r-r^m}{1-r^{m+1}}
                 =\left(\frac{m-2}{2(m-1)}\right)^{1/2}.
\]
In particular, we obtain $\kappa_{10}=0.6778994229\ldots$, the
same sharp radius as for the rational family used by Wang to
bound the classical Korenblum constant from above.
We also characterize all cases of equality at the sharp radius and
determine the rate at which $\kappa_m$ increases to $2^{-1/2}$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\D$ denote the open unit disc in the complex plane $\C$ and let
$\T:=\partial\D$. We denote by $A^2$ the Bergman space of all
holomorphic functions $f$ on $\D$ such that
\[
    \|f\|_{A^2}^2:=\int_{\D}|f(z)|^2\,dA(z)<\infty,
\]
where $dA$ is the normalized area measure on $\D$.

Korenblum \cite{Korenblum} asked whether there exists an absolute
constant $0<r<1$ such that, for any $f,g\in A^2$, one has
\begin{equation}\label{eq:classical}
  |f(z)|\leq |g(z)|\quad\text{for }r<|z|<1
  \quad\Longrightarrow\quad
  \|f\|_{A^2}\leq\|g\|_{A^2}.
\end{equation}
Korenblum, O'Neil, Richards and Zhu \cite{KORZ} proved
\eqref{eq:classical} when either $f$ or $g$ is a monomial.
Hayman \cite{Hayman} subsequently answered Korenblum's question in
the affirmative. We denote by $\kappa$ the supremum of the admissible
radii in \eqref{eq:classical}.

Recall that, for $f,g\in A^2$, we say that $g$ \emph{dominates} $f$,
and write $f\prec g$, if
\[
     \|fh\|_{A^2}\leq\|gh\|_{A^2}
\]
for every polynomial $h$ (see \cite{Korenblum,KR}). For a fixed
radius $r$, suppose that \eqref{eq:classical} holds for all pairs
in $A^2$. If $|f|\leq |g|$ on the annulus, then $|fh|\leq|gh|$
there for every polynomial $h$. Applying \eqref{eq:classical} to
$fh$ and $gh$, we obtain $f\prec g$. Conversely, taking $h=1$, we
recover the norm inequality in \eqref{eq:classical}.

When $f$ and $g$ are bounded, we may take any $h\in A^2$ in the
definition of domination. Indeed, if polynomials $p_n$ converge to
$h$ in $A^2$, then
\[
  \|fp_n-fh\|_{A^2}\leq\|f\|_\infty\|p_n-h\|_{A^2}\longrightarrow0,
\]
and similarly for $g$. We may therefore pass to the limit in
$\|fp_n\|_{A^2}\leq\|gp_n\|_{A^2}$.

In his study of the upper bound for $\kappa$, Wang \cite{Wang}
considered the domination
\[
        z^m+a\prec z(1+\overline a z^m).
\]
For $|a|<1$, both $1+\overline a z^m$ and its reciprocal belong to
$H^\infty(\D)$. As $h$ ranges over $A^2$, so does
$(1+\overline a z^m)h$. Thus we can equivalently ask when $z$
dominates the function
\begin{equation}\label{eq:wang}
         \varphi(z)=\frac{a+z^m}{1+\overline a z^m}.
\end{equation}
In \eqref{eq:wang}, $\varphi(z)-\varphi(0)$ vanishes to order $m$ at
the origin. How large a radius can we take if we retain only this
order of vanishing and allow an arbitrary holomorphic self-map of $\D$?

To make this precise, for each positive integer $m$ we let
\[
 \calS_m:=\big\{\varphi\in H^\infty(\D):
      \|\varphi\|_\infty\leq 1,\quad
      \varphi(z)=\varphi(0)+O(z^m)\ \text{as }z\to0\big\}.
\]
Thus we require only that the coefficients of $z,\ldots,z^{m-1}$
vanish. In particular, we allow terms of degree greater than $m$
even when the degree is not a multiple of $m$. We denote by
$\kappa_m$ the supremum of all $r\in(0,1)$ such that, for every
$\varphi\in\calS_m$,
\begin{equation}\label{eq:problem}
   |\varphi(z)|\leq |z|\quad\text{for }r<|z|<1
   \quad\Longrightarrow\quad \varphi\prec z.
\end{equation}
For each $m$ we have
\[
      \kappa\leq\kappa_m\leq\kappa_{m+1}\leq 2^{-1/2}.
\]
Indeed, we obtain the first inequality by taking $f=\varphi h$
and $g=zh$ in \eqref{eq:classical}, and the second by the inclusion
$\calS_{m+1}\subset\calS_m$. For the last inequality, observe that
the constant function $\varphi(z)=r$ satisfies the pointwise
comparison in \eqref{eq:problem}. Taking $h=1$, we would then need
$r^2\leq\|z\|_{A^2}^2=1/2$.

We now state our main result.

\begin{thm}\label{thm:main}
For each integer $m\geq10$, let
\[
 a_m:=\left(\frac{m-2}{2(m-1)}\right)^{1/2}
 \qquad\text{and}\qquad
 t_m:=\left(\frac{2}{(m-1)(m-2)}\right)^{1/2}.
\]
Then $\kappa_m=R_m$, where $R_m$ is the unique solution in $(0,1)$ of
\begin{equation}\label{eq:root}
       R_m-R_m^m=a_m(1-R_m^{m+1}).
\end{equation}
More precisely, if $\varphi\in\calS_m$ and $|\varphi(z)|\leq |z|$
for $R_m<|z|<1$, then for every $h\in A^2$ we have
\begin{equation}\label{eq:dom}
            \|\varphi h\|_{A^2}\leq\|zh\|_{A^2}.
\end{equation}
For $h\not\equiv0$, we have equality if and only if, for some
$\eta,\xi\in\T$ and $C\in\C\setminus\{0\}$,
\begin{equation}\label{eq:extremals}
 \varphi(z)=\eta\,\frac{a_m+\xi z^m}{1+a_m\xi z^m}
 \qquad\text{and}\qquad
 h(z)=C\,\frac{1+a_m\xi z^m}{(1-t_m\xi z^m)^2}.
\end{equation}
\end{thm}

For $m=10$ we have $a_{10}=2/3$ and $t_{10}=1/6$. In this case
we can write \eqref{eq:root} as
\[
    2R_{10}^{11}-3R_{10}^{10}+3R_{10}-2=0.
\]
Thus $R_{10}=0.6778994229\ldots$ is the sharp radius both for
Wang's family \eqref{eq:wang} with $m=10$ and for the full
class $\calS_{10}$.
For the unrestricted problem we obtain only $\kappa\leq R_{10}$.

\begin{cor}\label{cor:asym}
For every $m\geq10$, we have $\kappa_m<\kappa_{m+1}$. Moreover,
as $m\to\infty$,
\begin{equation}\label{eq:asym}
    \kappa_m=\left(\frac{m-2}{2(m-1)}\right)^{1/2}
               +\frac{2^{-m/2}}{2e^{1/2}}\big(1+o(1)\big).
\end{equation}
\end{cor}

To explain the main difficulty, assume after a rotation that
$\varphi(0)=a\geq0$. By Schwarz's lemma, we can write
\[
      \frac{\varphi(z)-a}{1-a\varphi(z)}=z^m U(z),
      \qquad \|U\|_\infty\leq1.
\]
When $a=a_m$, we express the difference of the squared norms in
\eqref{eq:dom} as a sum of nonnegative terms. By setting each term
equal to zero, we recover both functions in \eqref{eq:extremals}.
By concavity, we can also treat $a<a_m$.

However, from the annular comparison we only have $a\leq R_m$,
and we may well have $a>a_m$. For instance, take $m=10$ and
$\varphi(z)=0.67+0.1(z^{10}+z^{11})$. By convexity, we have
$0.67+0.1(\rho^{10}+\rho^{11})<\rho$ for $0.677\leq\rho\leq1$,
as one sees by checking the two endpoints. Thus $\varphi$ satisfies
our hypothesis and $\varphi(0)>a_{10}$.

For $a_m<a\leq R_m$, we change the weights in the sum of squares
so that the only negative term is a multiple of $|h(0)|^2$. We
need to know how large this multiple can be. The extreme case in
which $U$ is a unimodular constant is particularly instructive.
In this case we have
\[
     \max_{|z|=R_m}|\varphi(z)|
           =\frac{a+R_m^m}{1+aR_m^m}>R_m
\]
by \eqref{eq:root}. Thus the closer $U$ is to a unimodular
constant, the less room we expect to have for $a$ to exceed $a_m$.

To make this precise, we average the pointwise comparison on the
inner circle against a measure chosen in terms of $U$. We obtain
an upper bound for $a-a_m$ involving the first six coefficients of
$U$. We then use the same six coefficients to estimate how much
the Hardy space norm decreases when we multiply a Taylor polynomial
by $U$ and truncate the product at the same order. This is how we control
the negative term for every $h\in A^2$.

In Section~\ref{sec:squares} we prove the identity and establish
sharpness. In Sections~\ref{sec:circle} and~\ref{sec:proof} we treat
the case $a>a_m$. Finally, in Section~\ref{sec:questions} we prove
Corollary~\ref{cor:asym} and return to the formulation in terms of
$f$ and $g$.

\bigskip

\section{A sum of squares and the extremal functions}\label{sec:squares}

\subsection{The radius and the annular condition}
Throughout Sections~\ref{sec:squares}--\ref{sec:proof} we fix an
integer $m\geq10$ and write $r=R_m$. To see where the equation for
$r$ comes from, let us first consider the functions in
\eqref{eq:wang}, allowing a rotation of the variable. For
$0\leq a<1$ and $\xi\in\T$, put
\[
        \varphi_{a,\xi}(z)=\frac{a+\xi z^m}{1+a\xi z^m}.
\]
On $|z|=\rho$ we have
\[
  1-|\varphi_{a,\xi}(z)|^2
      =\frac{(1-a^2)(1-\rho^{2m})}{|1+a\xi z^m|^2}.
\]
We attain the maximum of $|\varphi_{a,\xi}|$ by choosing $z$ so that
$\xi z^m=\rho^m$. Thus for $0<\rho<1$ we have
\begin{equation}\label{eq:F}
 \max_{|z|=\rho}|\varphi_{a,\xi}(z)|
   =\frac{a+\rho^m}{1+a\rho^m}\leq\rho
   \quad\Longleftrightarrow\quad
   a\leq F_m(\rho):=\frac{\rho-\rho^m}{1-\rho^{m+1}}.
\end{equation}

We claim that $F_m$ is strictly increasing on $(0,1)$. Indeed,
by differentiation we obtain
\begin{align*}
 (1-\rho^{m+1})^2F_m'(\rho)
   &=1-\rho^{2m}-m\rho^{m-1}(1-\rho^2)\\*
   &=(1-\rho^2)\left(\sum_{j=0}^{m-1}\rho^{2j}-m\rho^{m-1}\right)>0.
\end{align*}
For the last inequality we used the fact that the geometric mean
of $1,\rho^2,\ldots,\rho^{2m-2}$ is $\rho^{m-1}$ and these numbers
are not all equal. By cancelling $1-\rho$ in \eqref{eq:F}, we have
\[
 F_m(0)=0,\qquad \lim_{\rho\to1^-}F_m(\rho)
        =\frac{m-1}{m+1}\geq\frac9{11}>2^{-1/2}>a_m .
\]
Consequently there is a unique $r\in(0,1)$ such that $F_m(r)=a_m$.
Rearranging this equality, we have
\begin{equation}\label{eq:rb}
                  r-a_m=r^m(1-a_m r)>0.
\end{equation}
In particular, by \eqref{eq:F} we have
$|\varphi_{a_m,\xi}(z)|\leq|z|$ for $r<|z|<1$.

For a general $\varphi\in\calS_m$, we can still check the annular
condition on the inner circle alone. In one direction, by continuity
we have $|\varphi(z)|\leq r$ on $|z|=r$. Conversely, suppose that we
have this last bound. For $r<\rho<1$, on the two boundary circles of
$r<|z|<\rho$ we have, respectively,
\[
   \left|\frac{\varphi(z)}z\right|\leq 1
      \qquad\text{and}\qquad
   \left|\frac{\varphi(z)}z\right|\leq\frac1\rho.
\]
By the maximum modulus principle, for fixed $z$ with $r<|z|<1$
we have $|\varphi(z)/z|\leq1/\rho$ for every $\rho>|z|$ with
$\rho<1$. Letting $\rho\to1^-$, we recover the annular condition.

\subsection{The difference of the squared norms}
Let $\varphi$ satisfy the assumptions of Theorem~\ref{thm:main}.
Multiplying $\varphi$ by a unimodular constant, we may assume that
$\varphi(0)=a\geq0$. By the maximum modulus principle on $|z|<r$,
we have $a\leq r<1$. Since the map $w\mapsto(w-a)/(1-aw)$ sends
$\D$ onto itself and $\varphi(z)-a=O(z^m)$, we can write
\begin{equation}\label{eq:schur}
 \frac{\varphi(z)-a}{1-a\varphi(z)}=z^m U(z),
 \qquad\text{or equivalently}\qquad
 \varphi(z)=\frac{a+z^mU(z)}{1+az^mU(z)}.
\end{equation}
Applying Schwarz's lemma successively $m$ times, we have
$\|U\|_\infty\leq1$. We call a holomorphic function on $\D$ with
this bound a Schur function.

Our first step is to remove the denominator in \eqref{eq:schur}.
Given $h\in A^2$, set
\[
        X(z):=\frac{h(z)}{1+az^mU(z)},\qquad
        Y(z):=z^mU(z)X(z).
\]
Since $1-a\leq|1+az^mU(z)|\leq1+a$, we have $X\in A^2$.
Conversely, given $X\in A^2$, we recover $h$ by taking
$h=X+aY$. In particular, $h(0)=X(0)$. Now
\[
             \varphi h=aX+Y,\qquad zh=z(X+aY).
\]
Thus we need to prove that for every $X\in A^2$,
\begin{equation}\label{eq:Qa}
 Q_a(X):=\|z(X+aY)\|_{A^2}^2-\|aX+Y\|_{A^2}^2\geq0.
\end{equation}
The advantage of working with $X$ is that, with $X$ and $U$ fixed,
we can vary $a$ while keeping $Y$ fixed. In particular, $Q_a(X)$
is a quadratic polynomial in $a$.

Write $X(z)=\sum_{j\geq0}x_jz^j$ and $Y(z)=\sum_{j\geq0}y_jz^j$.
Since $Y=z^mUX$, we have $y_0=\cdots=y_{m-1}=0$. Recall that
the monomials are orthogonal in $A^2$ and that
\[
       \|z^j\|_{A^2}^2=2\int_0^1\rho^{2j+1}\,d\rho=\frac1{j+1}.
\]
In the first norm in \eqref{eq:Qa} we have an extra factor of $z$.
Consequently
\begin{equation}\label{eq:parseval}
 Q_a(X)=\sum_{j\geq0}
 \left(\frac{|x_j+ay_j|^2}{j+2}-\frac{|ax_j+y_j|^2}{j+1}\right).
\end{equation}

\subsection{The critical value of the constant term}
We first explain how to find $a_m$ from \eqref{eq:parseval}. Since
$Y/z=z^{m-1}UX$, we have
\begin{equation}\label{eq:basic}
\begin{aligned}
 0&\leq\int_\D |z|^{2m-2}(1-|U(z)|^2)|X(z)|^2\,dA(z)\\
  &=\|z^{m-1}X\|_{A^2}^2-\|Y/z\|_{A^2}^2\\
  &=\sum_{j\geq0}\frac{|x_j|^2}{j+m}
                        -\sum_{j\geq1}\frac{|y_j|^2}{j}.
\end{aligned}
\end{equation}
In \eqref{eq:parseval}, the coefficients of $|x_j|^2$ and $|y_j|^2$
are, respectively,
\[
  \frac1{j+2}-\frac{a^2}{j+1}
      =\frac{1-a^2}{j+1}-\frac1{(j+1)(j+2)}
\]
and
\[
  \frac{a^2}{j+2}-\frac1{j+1}
      =-\frac{1-a^2}{j+2}-\frac1{(j+1)(j+2)}.
\]
To cancel the terms of order $1/j$ in both coefficients, we
subtract $1-a^2$ times \eqref{eq:basic} from $Q_a(X)$. Since
$y_0=0$, the coefficient of $|x_0|^2$ that remains is
\begin{equation}\label{eq:x0}
 \frac12-a^2-\frac{1-a^2}{m}
       =\frac{m-1}{m}(a_m^2-a^2).
\end{equation}
At $a=a_m$ this coefficient vanishes. We next show that at this
same value of $a$ we can complete a square for each $j\geq1$.

\begin{prop}\label{prop:sq}
For every Schur function $U$ and $X\in A^2$, with $Y=z^mUX$, we have
\begin{equation}\label{eq:sq}
\begin{aligned}
 Q_{a_m}(X)
   ={}&(1-a_m^2)\int_{\D}|z|^{2m-2}
              (1-|U(z)|^2)|X(z)|^2\,dA(z)\\
    &+\frac{m-2}{2}\sum_{j\geq1}
       \frac{j}{(j+1)(j+2)(j+m)}
       \left|x_j-t_m\frac{j+m}{j}y_j\right|^2.
\end{aligned}
\end{equation}
Suppose $X\not\equiv0$. Then $Q_a(X)>0$ for $0\leq a<a_m$, and
$Q_{a_m}(X)=0$ if and only if, for some $\xi\in\T$ and $C\neq0$,
\begin{equation}\label{eq:UX}
          U(z)=\xi\qquad\text{and}\qquad
          X(z)=\frac{C}{(1-t_m\xi z^m)^2}.
\end{equation}
\end{prop}

\begin{proof}
After the subtraction described above, for every $j\geq1$ the
coefficients of $|x_j|^2$ and $|y_j|^2$ are given by
\begin{align*}
 \frac1{j+2}-\frac{a_m^2}{j+1}-\frac{1-a_m^2}{j+m}
     &=\frac{(m-2)j}{2(j+1)(j+2)(j+m)},\\*
 \frac{a_m^2}{j+2}-\frac1{j+1}+\frac{1-a_m^2}{j}
     &=\frac{j+m}{(m-1)j(j+1)(j+2)}.
\end{align*}
As for the mixed term, we have
\[
 2a_m\left(\frac1{j+2}-\frac1{j+1}\right)\re(x_j\overline{y_j})
     =-\frac{2a_m}{(j+1)(j+2)}\re(x_j\overline{y_j}).
\]
Factoring out the coefficient of $|x_j|^2$ and using
$(m-2)t_m=2a_m$ and $(m-2)t_m^2=2/(m-1)$, we are left with
\[
 |x_j|^2-2t_m\frac{j+m}{j}\re(x_j\overline{y_j})
       +t_m^2\frac{(j+m)^2}{j^2}|y_j|^2
      =\left|x_j-t_m\frac{j+m}{j}y_j\right|^2.
\]
Together with \eqref{eq:x0} this proves \eqref{eq:sq}.

Suppose that $X\not\equiv0$ and $Q_{a_m}(X)=0$. Both terms on the
right of \eqref{eq:sq} must vanish. Since the integrand is continuous
and nonnegative, we have $|U(z)|=1$ at any point $z\neq0$ at which
$X(z)\neq0$. By the maximum modulus principle $U$ is a unimodular
constant, say $\xi$. Hence $y_j=\xi x_{j-m}$ for $j\geq m$.
Setting each square in \eqref{eq:sq} equal to zero, we have
\[
 x_1=\cdots=x_{m-1}=0,\qquad
 x_j=t_m\xi\frac{j+m}{j}x_{j-m}\quad\text{for }j\geq m.
\]
For $1\leq j<m$, starting with $x_j=0$ and iterating, we obtain
$x_{j+km}=0$ for every $k\geq0$. Starting instead with $x_0$, for
each $k\geq1$ we have
\[
   x_{km}=(t_m\xi)^k\left(\prod_{j=1}^k\frac{j+1}{j}\right)x_0
                   =(k+1)(t_m\xi)^k x_0 .
\]
Thus $x_0\neq0$ and
\[
    X(z)=x_0\sum_{k\geq0}(k+1)(t_m\xi z^m)^k
                      =\frac{x_0}{(1-t_m\xi z^m)^2}.
\]
Conversely, for the functions in \eqref{eq:UX} we have $|U|=1$
and the same coefficient relations, so $Q_{a_m}(X)=0$.

It remains to consider $a<a_m$. Since $|Y(z)|\leq|z|^m|X(z)|$
and $m>1$, we have
\[
  Q_0(X)\geq\int_{\D}(|z|^2-|z|^{2m})|X(z)|^2\,dA(z)>0.
\]
Also, by \eqref{eq:Qa}, with $X$ and $U$ fixed,
\[
 \frac{d^2}{da^2}Q_a(X)
       =2\big(\|zY\|_{A^2}^2-\|X\|_{A^2}^2\big)<0 .
\]
By concavity, for $0\leq a<a_m$ we conclude that
\[
 Q_a(X)\geq\left(1-\frac{a}{a_m}\right)Q_0(X)
                  +\frac{a}{a_m}Q_{a_m}(X)>0. \qedhere
\]
\end{proof}

\subsection{Sharpness}
For $a=a_m$ and $U,X$ as in \eqref{eq:UX}, we have
$\varphi=\varphi_{a_m,\xi}$ and $h=(1+a_m\xi z^m)X$. We have
already checked the annular condition in \eqref{eq:F}. Restoring
the unimodular factor in $\varphi$, we obtain precisely the pairs
in \eqref{eq:extremals}.

We now increase the inner radius to any $R$ with $r<R<1$.
Since $F_m$ is strictly increasing, we can choose
\[
              a_m=F_m(r)<a<F_m(R).
\]
For every $\rho>R$ with $\rho<1$ we have $a<F_m(\rho)$, so by
\eqref{eq:F} we still have $|\varphi_{a,\xi}(z)|\leq|z|$ on the
smaller annulus. Keep $U$ and $X$ as in \eqref{eq:UX}. Since
$a_m$ now lies between $0$ and $a$, by concavity we have
\[
  0=Q_{a_m}(X)\geq\left(1-\frac{a_m}{a}\right)Q_0(X)
                           +\frac{a_m}{a}Q_a(X).
\]
Hence $Q_a(X)\leq-(a-a_m)Q_0(X)/a_m<0$. Taking
$h=(1+a\xi z^m)X$, we conclude that
$\|\varphi_{a,\xi}h\|_{A^2}>\|zh\|_{A^2}$. This proves
$\kappa_m\leq r$.

\bigskip

\section{The comparison on the inner circle}\label{sec:circle}

We now assume that $a_m<a\leq r$. By \eqref{eq:x0}, if we use
the same subtraction as in Section~\ref{sec:squares}, we have a
negative coefficient of $|x_0|^2$. Its absolute value is proportional
to $a^2-a_m^2$. In this section we use the annular hypothesis to
bound $a-a_m$ in terms of the Taylor coefficients of $U$.

\subsection{From the inner circle to a bound on the real part}
For $|z|=r$, write $w=z^mU(z)$. By \eqref{eq:schur} and the bound
$|\varphi(z)|\leq r$, we have
\[
       |a+w|^2\leq r^2|1+aw|^2.
\]
Expanding both squares and completing the square in $w$, we obtain
\begin{align*}
  (1-a^2r^2)|w|^2+2a(1-r^2)\re w&\leq r^2-a^2,\\*
  \left|w+\frac{a(1-r^2)}{1-a^2r^2}\right|
                   &\leq\frac{r(1-a^2)}{1-a^2r^2}.
\end{align*}
In particular,
\[
      \re w\leq\frac{r(1-a^2)-a(1-r^2)}{1-a^2r^2}
              =\frac{r-a}{1-ra}.
\]
Writing $z=r\zeta$ and dividing by $r^m$, for every $\zeta\in\T$
we have
\begin{equation}\label{eq:inner}
  \re\big(\zeta^m U(r\zeta)\big)\leq c,\qquad
  c:=\frac{r-a}{r^m(1-ra)}.
\end{equation}
At $a=a_m$ the right-hand side is $1$ by \eqref{eq:rb}. In fact,
\begin{align*}
 1-c
 &=\frac1{r^m}\left(\frac{r-a_m}{1-ra_m}-\frac{r-a}{1-ra}\right)\\*
 &=\frac{(a-a_m)(1-r^2)}{r^m(1-ra_m)(1-ra)}
   =\frac{(a-a_m)(1-r^{m+1})}{r^m(1-ra)}.
\end{align*}
In the last step we used
$1-r^2=1-ra_m-r(r-a_m)=(1-ra_m)(1-r^{m+1})$.
Thus $0\leq c<1$ and
\begin{equation}\label{eq:ac}
       a-a_m=\frac{r^m(1-ra)}{1-r^{m+1}}(1-c).
\end{equation}

Our aim is to find a lower bound for $c$ by averaging
\eqref{eq:inner}. With normalized arc length, the average on the
left is zero, since the Taylor series of $z^mU(rz)$ has no constant
term. We will instead choose a probability measure for which the
first terms in the average are squares of Taylor coefficients of $U$.

\subsection{Bounds for the radius}
We first record how small the factor $r^m$ in \eqref{eq:ac} is.
We use terminating decimals to denote exact rational numbers in
the proof.

\begin{lem}\label{lem:r}
For every $m\geq10$ we have
\begin{equation}\label{eq:small}
 \frac23<r<2^{-1/2},\qquad r^m<0.021,\qquad 8(r-a_m)<0.1.
\end{equation}
Moreover, $R_{10}<0.678$ and $m(m+1)r^m<2$ for $m\geq11$.
\end{lem}

\begin{proof}
By \eqref{eq:rb}, $r>a_m\geq2/3$. To prove $r<q$ for a given
$q\in(0,1)$, by the strict monotonicity of $F_m$ it suffices to
check $F_m(q)>a_m$. Squaring both sides, this is equivalent to
\[
      2(m-1)(q-q^m)^2-(m-2)(1-q^{m+1})^2>0 .
\]
For $m=10$ we take $q=0.678$, and for $m=11,12,13$ we take
$q=0.683$. By substitution, the expression on the left is greater
than $0.002$, $0.10$, $0.09$ and $0.07$, respectively.

For $m\geq14$, take $q=2^{-1/2}$. We have
\begin{align*}
 q-a_m&=\frac{1}{2(m-1)(q+a_m)}>\frac1{4(m-1)},\\*
 q-F_m(q)&=\frac{(1-q^2)q^m}{1-q^{m+1}}<q^m .
\end{align*}
Since $52q^{14}<1$ and $mq/(m-1)<1$ for $m\geq14$,
we have $4(m-1)q^m<1$ for all such $m$. Hence $F_m(q)>a_m$.

To bound $m(m+1)r^m$, observe that for fixed $0<q\leq2^{-1/2}$
the ratio of successive terms in $m(m+1)q^m$ is $(m+2)q/m<1$
for $m\geq11$. Using the bounds for $r$ just proved, we obtain
\[
 m(m+1)r^m<
 \begin{cases}
     132(0.683)^{11}<2 &\text{if }11\leq m\leq13,\\
     210\cdot 2^{-7}<2 &\text{if }m\geq14 .
 \end{cases}
\]
In particular $r^m<2/132$ for $m\geq11$. Since
$(0.678)^{10}<0.021$, we have $r^m<0.021$ in all cases. Finally,
by \eqref{eq:rb} we have
\[
   8(r-a_m)\leq8r^m(1-a_m^2)
          <8\cdot0.021\cdot\frac59<0.1. \qedhere
\]
\end{proof}

\subsection{A coefficient inequality}
Write $U(z)=\sum_{j\geq0}u_jz^j$. For $k\geq0$, let
\[
             D_k:=1-\sum_{j=0}^k|u_j|^2 .
\]
We will need to estimate a single coefficient far out in the
series in terms of the first few coefficients. Since
$\sum_{j\geq0}|u_j|^2\leq1$, we immediately have
$|u_n|\leq D_k^{1/2}$ for $n>k$. To bound $1-c$ we will need
$D_k$ in place of $D_k^{1/2}$.

Recall that for a holomorphic function $P(z)=\sum_{j\geq0}p_jz^j$,
by Parseval's identity on each circle we have
\[
 \|P\|_{H^2}^2
   :=\sup_{0<\rho<1}\frac1{2\pi}\int_0^{2\pi}|P(\rho e^{it})|^2\,dt
   =\lim_{\rho\to1^-}\sum_{j\geq0}|p_j|^2\rho^{2j}
   =\sum_{j\geq0}|p_j|^2.
\]
Since $|U|\leq1$ in $\D$, we have
$\|UP\|_{H^2}\leq\|P\|_{H^2}$ for every $P\in H^2$.
In particular, with $P=1$ we obtain the bound on the coefficients
of $U$ used above and $1\geq D_0\geq D_1\geq\cdots\geq0$.

We give a short proof of the following form of Carlson's
inequalities \cite{Carlson}.

\begin{lem}\label{lem:carlson}
For every $k\geq0$ and $n\geq2k+1$, we have $|u_n|\leq D_k$.
\end{lem}

\begin{proof}
Choose $\eta\in\T$ so that $u_n=\eta|u_n|$. We want to multiply
$U$ by a polynomial in such a way that the first $k+1$ coefficients
remain unchanged, while the products $u_j\overline{u_j}$ all
contribute to the coefficient of $z^n$. To do this, take
\[
                   P(z)=1+\eta\sum_{j=0}^k\overline{u_j}z^{n-j}.
\]
Since $n-k>k$, the coefficients of $1,z,\ldots,z^k$ in $UP$ are
$u_0,\ldots,u_k$. The coefficient of $z^n$ is
\[
      u_n+\eta\sum_{j=0}^k|u_j|^2
             =\eta\left(|u_n|+\sum_{j=0}^k|u_j|^2\right).
\]
Keeping only these coefficients in $\|UP\|_{H^2}^2$, we obtain
\[
   \sum_{j=0}^k|u_j|^2+\left(|u_n|+\sum_{j=0}^k|u_j|^2\right)^2
       \leq\|UP\|_{H^2}^2\leq\|P\|_{H^2}^2
       =1+\sum_{j=0}^k|u_j|^2.
\]
Cancelling the common sum, we have $|u_n|+\sum_{j=0}^k|u_j|^2\leq1$.
\end{proof}

\subsection{Averaging on the inner circle}
We now return to \eqref{eq:inner}. We will only need $D_0,\ldots,D_5$
in the rest of the proof.

\begin{lem}\label{lem:average}
Under the assumption \eqref{eq:inner}, we have
\begin{equation}\label{eq:average}
     3(1-c)\leq D_0+\frac23D_1+\frac49D_2
                            +\frac13(D_3+D_4+D_5).
\end{equation}
\end{lem}

\begin{proof}
We first prove that
\begin{equation}\label{eq:moment}
    1-c\leq1-\sum_{j\geq0}r^j|u_j|^2+\frac{D_4}{27}.
\end{equation}
For a probability measure $\mu$ on $\T$, let
$\widehat\mu(n)=\int_\T\overline{\zeta}^{\,n}\,d\mu(\zeta)$.
Since the series for $U(r\zeta)$ converges uniformly on $\T$, we
may integrate \eqref{eq:inner} term by term to obtain
\begin{equation}\label{eq:int}
 c\geq\re\int_\T\zeta^m U(r\zeta)\,d\mu(\zeta)
       =\re\sum_{j\geq0}r^ju_j\overline{\widehat\mu(m+j)}.
\end{equation}
To obtain the squares in \eqref{eq:moment}, we would like to have
$\widehat\mu(m+j)=u_j$. We can arrange this for $0\leq j<m$
by prescribing the first terms of the Herglotz integral of $\mu$.

Indeed, since $|z^mU(z)|<1$ in $\D$, we have
\[
    \re\frac{1+z^mU(z)}{1-z^mU(z)}
       =\frac{1-|z^mU(z)|^2}{|1-z^mU(z)|^2}>0.
\]
At $z=0$ the quotient is $1$. By the Herglotz representation
theorem we may therefore write it as the integral of
$(\zeta+z)/(\zeta-z)$ against a probability measure $\mu$ on $\T$.
Expanding the kernel as $1+2\sum_{n\geq1}\overline{\zeta}^{\,n}z^n$,
we obtain
\begin{align*}
 1+2\sum_{n\geq1}\widehat\mu(n)z^n
   &=\int_\T\frac{\zeta+z}{\zeta-z}\,d\mu(\zeta)\\*
   &=\frac{1+z^mU(z)}{1-z^mU(z)}\\*
   &=1+2z^mU(z)+2z^{2m}U(z)^2+O(z^{3m}).
\end{align*}
Comparing the coefficients of $z^{m+j}$ and $z^{2m+j}$, for
$0\leq j<m$ we have
\begin{equation}\label{eq:two}
  \widehat\mu(m+j)=u_j,\qquad
  \widehat\mu(2m+j)-u_{m+j}=\sum_{i=0}^j u_i u_{j-i}.
\end{equation}

We split the error in replacing $\widehat\mu(m+j)$ by $u_j$ in
\eqref{eq:int} into two parts. For $m\leq j<2m$, by
\eqref{eq:two} and the Cauchy--Schwarz inequality we have
\begin{align*}
 \sum_{j=m}^{2m-1}r^j|u_j|\,|\widehat\mu(m+j)-u_j|
 &=r^m\sum_{j=0}^{m-1}r^j|u_{m+j}|
                      \left|\sum_{i=0}^j u_i u_{j-i}\right|\\*
 &\leq r^m D_4\left(\sum_{j=0}^{m-1}r^{2j}\right)^{1/2}
                                  \|U^2\|_{H^2}\\*
 &\leq \frac{r^mD_4}{(1-r^2)^{1/2}} .
\end{align*}
Here we used Lemma~\ref{lem:carlson} with $k=4$, since $m\geq10$,
and the fact that $\sum_{i=0}^ju_i u_{j-i}$ is the coefficient of
$z^j$ in $U^2$. For $j\geq2m$, we simply use
$|\widehat\mu(m+j)|\leq1$ and $|u_j|\leq1$. By
Lemma~\ref{lem:carlson} again,
\[
    \sum_{j\geq2m}r^j|u_j|\,|\widehat\mu(m+j)-u_j|
                      \leq \frac{2r^{2m}}{1-r}D_4.
\]
By \eqref{eq:small}, using $2^{-1/2}<0.71$ and $2^{1/2}<1.42$,
we have
\[
 \frac{r^m}{(1-r^2)^{1/2}}+\frac{2r^{2m}}{1-r}
    <0.021\cdot1.42+\frac{2(0.021)^2}{1-0.71}<\frac1{27}.
\]
Since the terms with $j<m$ contribute no error, we obtain
\eqref{eq:moment} from \eqref{eq:int}.

It remains to pass from \eqref{eq:moment} to \eqref{eq:average}.
For this purpose we can replace $r$ by its lower bound $2/3$.
Using nonnegativity to change the order of summation, we have
\begin{align*}
  3\left(1-\sum_{j\geq0}r^j|u_j|^2\right)
  &\leq3\left(1-\sum_{j\geq0}(2/3)^j|u_j|^2\right)\\*
  &=\sum_{k\geq0}(2/3)^k-\sum_{j\geq0}|u_j|^2
                                         \sum_{k\geq j}(2/3)^k\\*
  &=\sum_{k\geq0}(2/3)^kD_k.
\end{align*}
Since $D_k\leq D_5$ for $k\geq5$, we may bound the tail by
$3(2/3)^5D_5$. Adding $D_4/9$ from \eqref{eq:moment}, we obtain
\[
  3(1-c)\leq D_0+\frac23D_1+\frac49D_2+
                  \frac{24D_3+25D_4+32D_5}{81}.
\]
The reason for stopping at $k=5$ is that we can now give the last
three terms the same weight. Indeed,
\[
  27(D_3+D_4+D_5)-(24D_3+25D_4+32D_5)
             =3(D_3-D_5)+2(D_4-D_5)\geq0.
\]
This proves \eqref{eq:average}.
\end{proof}

\bigskip

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

By Proposition~\ref{prop:sq} and the sharpness argument in
Section~\ref{sec:squares}, it remains to show that $Q_a(X)>0$
for $a_m<a\leq r$ and $X\not\equiv0$. We will use the same
coefficients $x_j,y_j$ as in \eqref{eq:parseval}. Recall that
$Y=z^m UX$, so the coefficient of $z^j$ in $UX$ is $y_{j+m}$.

\subsection{Where the coefficients of \texorpdfstring{$U$}{U} enter}
In \eqref{eq:basic} we compared the coefficients of $X$ and $UX$
with the weights $1/(j+m)$. Before choosing new weights, let us
see what we gain by comparing the first $k+1$ coefficients of
the two functions. For $k\geq0$, put
\[
       T_k(X):=\sum_{j=0}^k\big(|x_j|^2-|y_{j+m}|^2\big).
\]
For $0\leq j\leq k$, we have $y_{j+m}=\sum_{i=0}^j u_i x_{j-i}$.
Hence the first $k+1$ coefficients of $UX$ agree with those of
$U(z)\sum_{j=0}^k x_jz^j$. In particular,
\begin{equation}\label{eq:trunc}
 \sum_{j=0}^k|y_{j+m}|^2
   \leq\left\|U(z)\sum_{j=0}^k x_jz^j\right\|_{H^2}^2
   \leq\left\|\sum_{j=0}^k x_jz^j\right\|_{H^2}^2
   =\sum_{j=0}^k|x_j|^2 .
\end{equation}
Here we only take the Hardy space norm of a polynomial and its
product with $U$, so we do not need $X\in H^2$.

Thus $T_k$ is a nonnegative quadratic form in $x_0,\ldots,x_k$.
For a constant function we have
\begin{equation}\label{eq:constant}
        T_k(x_0)=|x_0|^2\left(1-\sum_{j=0}^k|u_j|^2\right)
                =D_k|x_0|^2 .
\end{equation}
This is the connection with Lemma~\ref{lem:average}. To control
$(1-c)|x_0|^2$ we would like to keep enough of each $T_k(X)$
for $0\leq k\leq5$ to recover the right-hand side of
\eqref{eq:average} multiplied by $|x_0|^2$.

To pass from these finite sums to the Bergman norm, we use
summation by parts. For the moment let $s>0$. Since
\[
 \frac{1-a^2}{j+s}=\sum_{k\geq j}\delta_k,\qquad
 \delta_k:=\frac{1-a^2}{(k+s)(k+s+1)},
\]
by summing first in $k$ we have
\begin{equation}\label{eq:abel}
    \sum_{k\geq0}\delta_k T_k(X)
     =(1-a^2)\sum_{j\geq0}\frac{|x_j|^2-|y_{j+m}|^2}{j+s}.
\end{equation}
Indeed, for the terms involving $x_j$ we have
\[
 \sum_{k\geq0}\delta_k\sum_{j=0}^k|x_j|^2
   =\sum_{j\geq0}|x_j|^2\sum_{k\geq j}\delta_k
   =(1-a^2)\sum_{j\geq0}\frac{|x_j|^2}{j+s}.
\]
We can change the order of summation by nonnegativity. The last
series is finite since $X\in A^2$ and $(j+1)/(j+s)$ is bounded
for fixed $s>0$. The same argument applies to $UX\in A^2$,
so we can subtract the two sums.

\subsection{Choosing the weights}
At $s=m$ we recover exactly $1-a^2$ times \eqref{eq:basic}.
We will decrease $s$ slightly to ensure that, after subtracting
\eqref{eq:abel} from $Q_a(X)$, all terms except the one involving
$|x_0|^2$ are nonnegative.

By \eqref{eq:parseval} and \eqref{eq:abel}, after replacing
$j+m$ by $j$ in the sum involving $|y_{j+m}|^2$, we have
\begin{equation}\label{eq:remainder}
\begin{aligned}
 Q_a(X)-\sum_{k\geq0}\delta_k T_k(X)
  ={}&\sum_{j=0}^{m-1} e_j|x_j|^2\\
   &+\sum_{j\geq m}\left(e_j|x_j|^2+d_j|y_j|^2
             -\frac{2a\re(x_j\overline{y_j})}{(j+1)(j+2)}\right).
\end{aligned}
\end{equation}
Here we have used $y_0=\cdots=y_{m-1}=0$. For $j\geq0$ we put
\[
 e_j:=\frac1{j+2}-\frac{a^2}{j+1}-\frac{1-a^2}{j+s},
\]
and for $j\geq m$ we put
\[
 d_j:=\frac{a^2}{j+2}-\frac1{j+1}+\frac{1-a^2}{j+s-m}.
\]
To determine the sign of the quadratic form in $(x_j,y_j)$,
we first compute its determinant. For $j\geq m$ we have
\begin{align*}
 (j+1)(j+2)e_j&=(1-a^2)\frac{(s-1)(j+2)}{j+s}-1,\\*
 (j+1)(j+2)d_j&=(1-a^2)\frac{(m+2-s)(j+1)}{j+s-m}-1.
\end{align*}
When multiplying these expressions, we use the cancellation
\begin{align*}
 &\frac{(s-1)(j+2)}{j+s}+\frac{(m+2-s)(j+1)}{j+s-m}-1\\*
 &\quad=(j+1)(j+2)\left(\frac1{j+s-m}-\frac1{j+s}\right)
       =\frac{m(j+1)(j+2)}{(j+s)(j+s-m)}.
\end{align*}
Indeed, in the first numerator write $s-1=(j+s)-(j+1)$,
and in the second write $m+2-s=(j+2)-(j+s-m)$.
Subtracting $a^2$ from the product and dividing by
$(j+1)^2(j+2)^2$, we obtain
\begin{equation}\label{eq:det}
 e_jd_j-\frac{a^2}{(j+1)^2(j+2)^2}
   =\frac{(1-a^2)\big((1-a^2)(s-1)(m+2-s)-m\big)}
            {(j+1)(j+2)(j+s)(j+s-m)} .
\end{equation}

We can now choose $s$ independently of $j$. Since
$2(1-a_m^2)(m-1)=m$, we have
\begin{align*}
 &(1-a^2)(s-1)(m+2-s)-m\\*
 &\qquad=(1-a^2)(m-s)(s-3)-2(m-1)(a^2-a_m^2).
\end{align*}
For $s=m$ the first term vanishes and the second is negative.
To make the first term larger than the absolute value of the
second, we take $m-s$ proportional to $a-a_m$. More precisely,
for the rest of this section we put
\begin{equation}\label{eq:s}
                         s=m-8(a-a_m).
\end{equation}
By \eqref{eq:small}, $m-0.1<s<m$. Since $a_m<a\leq r<2^{-1/2}$,
we obtain
\begin{align*}
 &\frac{(1-a^2)(s-1)(m+2-s)-m}{a-a_m}\\*
 &\qquad=8(1-a^2)(s-3)-2(m-1)(a+a_m)\\*
 &\qquad>4(m-3.1)-2^{3/2}(m-1)>0 .
\end{align*}
For the last inequality, the expression on the right is positive
at $m=10$ and increases with $m$. Hence the determinant in
\eqref{eq:det} is strictly positive for every $j\geq m$.

\subsection{The coefficients of \texorpdfstring{$|x_j|^2$}{the squared moduli}}
We still need to check $e_j>0$ for $j\geq1$. We will also need
lower bounds for the first five of these coefficients when we
pass from $T_k(X)$ to $T_k(x_0)$. We compare them with $\delta_0$
since $\delta_0 T_0(X)=\delta_0 D_0|x_0|^2$.

\begin{lem}\label{lem:weights}
For $s$ as in \eqref{eq:s}, we have $e_j>0$ for all $j\geq1$.
Moreover,
\begin{equation}\label{eq:e}
   \frac{e_1}{\delta_0}>8,\qquad
   \frac{e_j}{\delta_0}>5\quad\text{for }2\leq j\leq5,\qquad
   0<\frac{-e_0}{\delta_0}<3(1-c).
\end{equation}
\end{lem}

\begin{proof}
For $j\geq1$, since $1-a^2>1/2$, we have
\begin{align*}
 \frac{e_j}{\delta_0}
 &=s(s+1)\left(\frac{j+2-1/(1-a^2)}{(j+1)(j+2)}-\frac1{j+s}\right)\\*
 &>s(s+1)\left(\frac{j}{(j+1)(j+2)}-\frac1{j+s}\right).
\end{align*}
The difference in parentheses is positive since $j(s-3)>2$,
and it increases with $s$. Substituting $s=9.9$ in the last
line, we obtain the lower bound
\[
           \frac{9.9\cdot10.9\,(6.9j-2)}{(j+1)(j+2)(j+9.9)}.
\]
At $j=1$ this is $8.085$. At $j=2,3,4,5$ it is greater than
$8.9$, $7.8$, $6.6$ and $5.6$, respectively.

For $j=0$ we return to \eqref{eq:x0}. Changing $m$ to $s$ in
the denominator of the subtracted term, we have
\begin{align*}
 -e_0
  &=\frac{m-1}{m}(a^2-a_m^2)
                   +(1-a^2)\left(\frac1s-\frac1m\right)\\*
  &=(a-a_m)\left(\frac{m-1}{m}(a+a_m)+\frac{8(1-a^2)}{ms}\right)>0 .
\end{align*}
We estimate the two factors separately. First, by \eqref{eq:ac}
and $1-ra\leq1-a^2$, we have
\begin{equation}\label{eq:diff}
 \frac{a-a_m}{\delta_0}
 =\frac{s(s+1)r^m(1-ra)}{(1-a^2)(1-r^{m+1})}(1-c)
 \leq\frac{m(m+1)r^m}{1-r^{m+1}}(1-c).
\end{equation}
For the second factor, since $8(1-a^2)/s<8/9.9<a+a_m$, we have
\[
   \frac{-e_0}{a-a_m}
       =a+a_m-\frac1m\left(a+a_m-\frac{8(1-a^2)}s\right)
       <a+a_m<2^{1/2}.
\]
By \eqref{eq:small}, $r^{m+1}<0.021\cdot 2^{-1/2}<0.02$.
For $m\geq11$, by Lemma~\ref{lem:r} and \eqref{eq:diff} we conclude
that
\[
       \frac{-e_0}{\delta_0}
           <\frac{2^{1/2}\cdot2}{0.98}(1-c)<3(1-c).
\]

For $m=10$ we use $a_{10}=2/3$, $a\leq R_{10}<0.678$ and $s>9.9$
to estimate the second factor more accurately. We have
\[
   \frac{-e_0}{a-a_{10}}
    <\frac9{10}\left(0.678+\frac23\right)
              +\frac{8\cdot(5/9)}{10\cdot9.9}<1.26 .
\]
Since $R_{10}^{10}<0.021$, by \eqref{eq:diff} we also have
\[
   \frac{-e_0}{\delta_0}
       <\frac{1.26\cdot110\cdot0.021}{0.98}(1-c)<3(1-c).
       \qedhere
\]
\end{proof}

By Lemma~\ref{lem:weights} and \eqref{eq:det}, for each $j\geq m$
the quadratic form in $(x_j,y_j)$ in \eqref{eq:remainder} is positive
definite. In fact, completing the square, we can write it as
\[
 e_j\left|x_j-\frac{a\,y_j}{e_j(j+1)(j+2)}\right|^2
    +\frac{1}{e_j}\left(e_jd_j-
             \frac{a^2}{(j+1)^2(j+2)^2}\right)|y_j|^2 .
\]
If $x_0=0$ and $X\not\equiv0$, take the least $j$ with $x_j\neq0$.
In \eqref{eq:remainder} we have a strictly positive contribution
from $e_j|x_j|^2$ if $j<m$ and from the displayed quadratic form
if $j\geq m$. All the remaining terms, including the $T_k(X)$, are
nonnegative. Thus $Q_a(X)>0$ in this case.

\subsection{Controlling the constant term}
Suppose $x_0\neq0$. Recall that $T_0(X)=D_0|x_0|^2$. By
\eqref{eq:remainder} and \eqref{eq:e}, keeping the terms
with indices up to five, we have
\begin{equation}\label{eq:T}
\begin{aligned}
 \frac{Q_a(X)}{\delta_0}
  >{}&\big(D_0-3(1-c)\big)|x_0|^2\\
     &+8|x_1|^2+5\sum_{j=2}^5|x_j|^2
       +\sum_{k=1}^5\frac{\delta_k}{\delta_0}T_k(X).
\end{aligned}
\end{equation}
The inequality is strict because $-e_0/\delta_0<3(1-c)$ and
$x_0\neq0$. By Lemma~\ref{lem:average}, it remains to show that
the second line of \eqref{eq:T} is at least
\begin{equation}\label{eq:target}
      \left(\frac23 D_1+\frac49 D_2+
                     \frac13(D_3+D_4+D_5)\right)|x_0|^2.
\end{equation}

We first explain how to recover a multiple of $D_k|x_0|^2$ from
$T_k(X)$. By \eqref{eq:trunc}, $T_k$ is a nonnegative quadratic
form. Hence its square root satisfies the triangle inequality,
as one sees by diagonalizing the form and taking the Euclidean
norm after multiplying each coordinate by the square root of the
corresponding eigenvalue. Applying this to $x_0=X-(X-x_0)$ and
using \eqref{eq:constant}, we have
\begin{align*}
  D_k^{1/2}|x_0|
   &\leq T_k(X)^{1/2}+T_k(X-x_0)^{1/2}\\*
   &\leq T_k(X)^{1/2}+
                           \left(\sum_{j=1}^k|x_j|^2\right)^{1/2}.
\end{align*}
In the second line we dropped the subtracted squares in $T_k(X-x_0)$.
For any $A>0$, by the Cauchy--Schwarz inequality we obtain
\[
 D_k|x_0|^2\leq
 \left(\frac{\delta_0}{\delta_k}+\frac1A\right)
 \left(\frac{\delta_k}{\delta_0}T_k(X)+A\sum_{j=1}^k|x_j|^2\right).
\]
Equivalently,
\begin{equation}\label{eq:Tk}
 \frac{\delta_k}{\delta_0}T_k(X)+A\sum_{j=1}^k|x_j|^2
 \geq\left(\frac{\delta_0}{\delta_k}+\frac1A\right)^{-1}D_k|x_0|^2.
\end{equation}

We now choose $A$ by looking at the coefficients in \eqref{eq:target}.
Since $s>9.9$, for $k\geq1$ we have
\begin{equation}\label{eq:ratio}
 \frac{\delta_0}{\delta_k}
    =\left(1+\frac{k}{s}\right)\left(1+\frac{k}{s+1}\right)
    \leq\left(1+\frac{k}{9.9}\right)\left(1+\frac{k}{10.9}\right).
\end{equation}
For $k=1$ we need the factor in parentheses in \eqref{eq:Tk} to
be at most $3/2$. By \eqref{eq:ratio},
$\delta_0/\delta_1<17/14$, so we take $A=7/2$ since
\mbox{$17/14+2/7=3/2$}. For $k=2$ we have $\delta_0/\delta_2<3/2$ and
we take $A=4/3$ since $3/2+3/4=9/4$. Thus
\begin{align*}
  \frac{\delta_1}{\delta_0}T_1(X)+\frac72|x_1|^2
      &\geq\frac23D_1|x_0|^2,\\*
  \frac{\delta_2}{\delta_0}T_2(X)+\frac43(|x_1|^2+|x_2|^2)
      &\geq\frac49D_2|x_0|^2 .
\end{align*}

For $k=3,4,5$ we use $A=1$ in all three cases. By
\eqref{eq:ratio} we have
\[
 \frac{\delta_0}{\delta_3}<\frac53,\qquad
 \frac{\delta_0}{\delta_4}<2,\qquad
 \frac{\delta_0}{\delta_5}<\frac73.
\]
Adding the three inequalities in \eqref{eq:Tk}, we obtain
\begin{align*}
 \sum_{k=3}^5\left(\frac{\delta_k}{\delta_0}T_k(X)
                                +\sum_{j=1}^k|x_j|^2\right)
    &\geq\left(\frac38D_3+\frac13D_4+\frac3{10}D_5\right)|x_0|^2\\*
    &\geq\frac13(D_3+D_4+D_5)|x_0|^2.
\end{align*}
For the last step we used $D_3/24\geq D_5/30$, since $D_3\geq D_5$.

We have now recovered all the terms in \eqref{eq:target}.
It remains to check how much of each $|x_j|^2$ we used. In the
five inequalities together, the coefficient of $|x_1|^2$ is
$7/2+4/3+3=47/6<8$. For $|x_2|^2$ it is $4/3+3=13/3<5$,
and for $j=3,4,5$ it is respectively $3,2,1$. Thus the second
line of \eqref{eq:T} is at least \eqref{eq:target}. Substituting
back into \eqref{eq:T}, by Lemma~\ref{lem:average} we conclude that
\begin{align*}
 \frac{Q_a(X)}{\delta_0}
 &>\bigg(D_0+\frac23D_1+\frac49D_2\\*
 &\qquad\quad+\frac13(D_3+D_4+D_5)-3(1-c)\bigg)|x_0|^2\geq0.
\end{align*}
This completes the proof of Theorem~\ref{thm:main}.

\bigskip

\section{The sharp radii and the quotient formulation}
\label{sec:questions}

\begin{proof}[Proof of Corollary~\ref{cor:asym}]
Since $\calS_{m+1}\subset\calS_m$, we have $R_m\leq R_{m+1}$ for
$m\geq10$. Suppose that $R_m=R_{m+1}$. Choose an extremal pair
$(\varphi,h)$ in \eqref{eq:extremals} with $m$ replaced by $m+1$.
Since the two annuli coincide and $\calS_{m+1}\subset\calS_m$,
we also have an extremal pair for $m$. By Theorem~\ref{thm:main},
for some $\eta,\xi\in\T$ we must have
\[
   \varphi(z)-\varphi(0)
     =\eta\,\frac{(1-a_m^2)\xi z^m}{1+a_m\xi z^m}.
\]
In particular, the coefficient of $z^m$ is $\eta\xi(1-a_m^2)\neq0$.
On the other hand, since $\varphi\in\calS_{m+1}$, this coefficient
must vanish. Thus $R_m<R_{m+1}$.

To prove \eqref{eq:asym}, by \eqref{eq:rb} and
Lemma~\ref{lem:r} we have
\[
    0<R_m-a_m=R_m^m(1-a_mR_m)<2^{-m/2}.
\]
In particular, $R_m$ and $a_m$ both tend to $2^{-1/2}$. To
replace $R_m^m$ by $a_m^m$ in the middle expression, we need to
compare their ratio even as the exponent grows. Since
$\log(1+x)\leq x$ for $x\geq0$, we have
\[
  0<m\log\frac{R_m}{a_m}
     \leq m\frac{R_m-a_m}{a_m}
     \leq\frac{m2^{-m/2}}{a_m}\longrightarrow0.
\]
Taking exponentials, we obtain $(R_m/a_m)^m\to1$. Also
\[
  2^{m/2}a_m^m=\left(1-\frac1{m-1}\right)^{m/2}
                                  \longrightarrow e^{-1/2}.
\]
Substituting into \eqref{eq:rb}, we conclude that
\[
  2^{m/2}(R_m-a_m)=\left(\frac{R_m}{a_m}\right)^m
          2^{m/2}a_m^m(1-a_mR_m)\longrightarrow\frac{1}{2e^{1/2}},
\]
as desired.
\end{proof}

We now return to the pair $f,g$ in \eqref{eq:classical}. If
$f=\varphi h$ and $g=zh$, then $f/g=\varphi/z$ wherever $g\neq0$.
Dividing $\varphi(z)=\varphi(0)+O(z^m)$ by $z$, we obtain a
condition on the Laurent expansion of $f/g$. For $m=10$ we allow
a simple pole at the origin, but require the coefficients of
$1,z,\ldots,z^8$ to vanish.

\begin{cor}\label{cor:quotient}
Let $m\geq10$ be an integer and let $f,g\in A^2$ with
$g\not\equiv0$. Suppose that
$f/g$ extends holomorphically to $\D\setminus\{0\}$ and that for
some $\lambda\in\C$,
\begin{equation}\label{eq:laurent}
          \frac{f(z)}{g(z)}=\frac{\lambda}{z}+O(z^{m-1})
                  \quad\text{as }z\to0.
\end{equation}
If $|f(z)|\leq|g(z)|$ for $R_m<|z|<1$, then
$\|f\|_{A^2}\leq\|g\|_{A^2}$, and the radius $R_m$ is best possible.
Equality holds if and only if, for some $\eta,\xi\in\T$ and
$C\in\C\setminus\{0\}$,
\[
   f(z)=C\eta\,\frac{a_m+\xi z^m}{(1-t_m\xi z^m)^2},
   \qquad
   g(z)=Cz\,\frac{1+a_m\xi z^m}{(1-t_m\xi z^m)^2}.
\]
\end{cor}

\begin{proof}
By \eqref{eq:laurent}, $\varphi(z):=zf(z)/g(z)$ extends holomorphically
to $\D$ with $\varphi(z)=\lambda+O(z^m)$ at the origin. On the
annulus $R_m<|z|<1$ we have $|\varphi(z)|\leq|z|$ wherever
$g(z)\neq0$, and hence everywhere on the annulus by continuity.
For each $R_m<\rho<1$, by the maximum modulus principle we have
$|\varphi(z)|\leq\rho$ for $|z|\leq\rho$. Thus $\varphi\in\calS_m$.

Suppose first that $g(0)=0$. Then $h=g/z$ extends holomorphically
across $0$. Also $h$ is bounded on $|z|\leq1/2$, and on
$1/2<|z|<1$ we have $|h(z)|\leq2|g(z)|$. Hence $h\in A^2$.
Since $f=\varphi h$ wherever $g\neq0$, we have this identity on
$\D$. By Theorem~\ref{thm:main},
\[
          \|f\|_{A^2}=\|\varphi h\|_{A^2}
             \leq\|zh\|_{A^2}=\|g\|_{A^2}.
\]
For equality, we substitute the two functions in \eqref{eq:extremals}
into $f=\varphi h$ and $g=zh$. Cancelling $1+a_m\xi z^m$ in
the product $\varphi h$, we recover exactly the pairs in the
statement of the corollary.

Suppose next that $g(0)\neq0$. Then $f/g$ is holomorphic at $0$,
so $\lambda=0$ in \eqref{eq:laurent}. Thus $\varphi(z)=O(z^m)$.
Applying Schwarz's lemma $m$ times, we have
$|\varphi(z)|\leq |z|^m$. Therefore
\[
   \|f\|_{A^2}^2
        \leq\int_\D |z|^{2m-2}|g(z)|^2\,dA(z)
        <\|g\|_{A^2}^2,
\]
where the last inequality follows from $m>1$ and $g\not\equiv0$.

Finally, for $R_m<R<1$ use $f=\varphi_{a,\xi}h$ and $g=zh$
from the end of Section~\ref{sec:squares}. We have
\[
       \frac{f(z)}{g(z)}=\frac{a}{z}
          +\frac{(1-a^2)\xi z^{m-1}}{1+a\xi z^m},
\]
so \eqref{eq:laurent} holds. These functions satisfy the pointwise
comparison on $R<|z|<1$ and $\|f\|_{A^2}>\|g\|_{A^2}$.
\end{proof}

\begin{rem}
For the quotient formulation, it is useful to distinguish the
restriction on the poles of $f/g$ from the vanishing of the
coefficients in \eqref{eq:laurent}. If $f/g$ is holomorphic throughout
$\D$, then the annular comparison implies $|f/g|\leq1$ on $\D$
by the maximum modulus principle. In this case we have the norm
inequality for every radius. Thus among the pairs in
Corollary~\ref{cor:quotient}, we only need to consider those for
which $\lambda\neq0$ to determine the sharp radius.
\end{rem}

\pagebreak[3]
What happens if we allow a simple pole at $0$ and impose no
restriction on the holomorphic part of $f/g$? In this case we
require only that
\[
           \frac{f(z)}{g(z)}=\frac{\lambda}{z}+O(1)
                         \quad\text{as }z\to0
\]
and that $f/g$ have no other poles in $\D$. We claim that the sharp
radius for these pairs is exactly $\kappa_1$.

Indeed, if the pole is present, then $g(0)=0$. As in the proof of
Corollary~\ref{cor:quotient}, we have $h=g/z\in A^2$ and
$\varphi=zf/g\in\calS_1$. Hence every radius admissible in
\eqref{eq:problem} for $m=1$ is admissible for these pairs. For
the converse, take any $\varphi\in\calS_1$ satisfying the annular
comparison and any nonzero $h\in A^2$. With $f=\varphi h$ and
$g=zh$, the quotient $f/g=\varphi/z$ has at most a simple pole at
the origin. The norm comparison for $f,g$ is precisely
$\|\varphi h\|_{A^2}\leq\|zh\|_{A^2}$.

Since
\[
   \kappa\leq\kappa_1\leq\kappa_2\leq\cdots\leq\kappa_9
                         \leq\kappa_{10}=R_{10},
\]
we are led to the following question.\nopagebreak[4]
\begin{ques}
Do we have $\kappa_1=R_{10}$? Equivalently, in
Corollary~\ref{cor:quotient} with $m=10$, can we allow arbitrary
coefficients of $1,z,\ldots,z^8$ in the Laurent expansion of $f/g$
and still retain the same sharp radius for the norm inequality?
\end{ques}

\medskip

\noindent\textbf{Statement on the use of AI.}
The results presented in this paper were obtained through
extensive discussions between the author and \mbox{ChatGPT} (OpenAI).
Many of the mathematical ideas underlying the proofs originated
with the author and were further developed in the course of
these discussions. ChatGPT contributed to the exploration of
various approaches, the development of several arguments, and
the detailed calculations and estimates involved in the proofs.
It was also used in the preparation and revision of the manuscript.

The author has carefully checked all the mathematical arguments
and calculations presented in this paper and takes full
responsibility for its contents.

\end{document}